\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\diam}{diam}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\distS}{d_{\mathbb S}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\trip}[3]{[#1,#2,#3]}
\hypersetup{pdftitle={Two sharp stability scales for common neighborhoods in four-dimensional diameter graphs},
    pdfsubject={Contributor: Sławomir Borzdyński}}

\begin{document}
\title[Stability of common neighborhoods]{Two sharp stability scales\\ for common neighborhoods\\ in four-dimensional diameter graphs}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 26, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex was used for research, writing and proof review.}

\begin{abstract}
    Let $a,b$ be two points at distance $d>0$ in a subset of $\R^4$ of diameter at most one.
    Consider points at distance at least $1-\alpha$ from both $a$ and $b$, and join two of them if their distance is at least $1-\beta$.
    We partition this common neighborhood into finitely many independent sets, retaining every adjacency between parts.
    For $\rho=\sqrt{\beta}+\alpha/d$ sufficiently small and positive, we determine two sharp bounds on the largest diameter of a part.
    A $2$-degenerate quotient can always be obtained at scale $\rho$, which is optimal even for sets of at most twelve points.
    For a drawing of the quotient by chords of a circle in which every two edges meet, the optimal scale is $\rho^{2/3}$.
    A chain of four-cycles forces this larger scale even if we only require the quotient to have no four-cycle.
\end{abstract}
\subjclass[2020]{Primary 52C10, Secondary 05C10, 05C15}
\keywords{Diameter graph, common neighborhood, convex thrackle, graph degeneracy, geometric stability}
\maketitle

\section{Introduction}

Let $a$ and $b$ be distinct points of a set of diameter one in $\R^4$.
Their common neighbors in the diameter graph lie on a two-dimensional sphere of radius $\sqrt{1-|a-b|^2/4}$.
A lemma of Kupavskii \cite[Lemma~3]{Ku2014} shows that the shorter great-circle arcs corresponding to any two diameter edges on this sphere intersect.
In particular, the graph induced by any finite set of common neighbors is $2$-degenerate.
We recover this fact below as a limiting case of our result.

The situation changes as soon as the edge lengths are allowed to fall slightly below one.
For instance, on a circle of diameter one, two small arcs about opposite points give complete bipartite graphs of arbitrarily large minimum degree.
Identifying the points of each arc gives a graph with a single edge.
Can we always obtain a $2$-degenerate graph by identifying points in sets of small diameter while retaining every edge between sets?
A related stability question occurs in the discussion of the four-dimensional Borsuk problem in \cite[Route R5]{ProofAtlas}.
Kolpakov \cite[Sections~17--18]{Ko2026Bor} uses common neighbors in the exact diameter graph to bound the number of sets of smaller diameter needed to cover a compact set.
Here we fix two points and study their common neighborhood, allowing separate errors in the distances to the two points and in the lengths of the edges.
We ask how small the parts can be for two different requirements on the quotient graph.

Throughout, $|\cdot|$ denotes the Euclidean norm.
Let $K\subset\R^4$ have diameter at most one and let $a,b\in K$, with $d=|a-b|>0$.
For $0\le\alpha,\beta<1$ put
$$
    N_\alpha(a,b)=\{x\in K:\min\{|x-a|,|x-b|\}\ge 1-\alpha\}.
$$
For $S\subset K$ let $G_\beta(S)$ be the graph on $S$ in which $x$ and $y$ are adjacent if $|x-y|\ge 1-\beta$.
We call $a$ and $b$ the \emph{anchors}.

For a partition $\mathcal P$ of $S$ into independent sets, two distinct members of $\mathcal P$ are adjacent in the \emph{quotient graph} if some edge of $G_\beta(S)$ joins them.
Thus the parts need not be connected, and the choice of a representative in each part plays no role.
Recall that a finite graph is \emph{$2$-degenerate} if each of its nonempty subgraphs has a vertex of degree at most two.

\begin{theorem}\label{thm:main}
    There exist absolute constants $c,C,\rho_0>0$ with the following properties.
    Suppose that
    \begin{equation}\label{eq:scale}
        0<\rho=\sqrt{\beta}+\frac{\alpha}{d}\le\rho_0.
    \end{equation}
    \begin{enumerate}
        \item[\textup{(i)}] Every $S\subset N_\alpha(a,b)$ has a finite partition into relatively Borel sets of diameter at most $C\rho$ which are independent in $G_\beta(S)$ and whose quotient graph is $2$-degenerate.
        \item[\textup{(ii)}] For each choice of $0<d\le1$ and $\alpha,\beta$ satisfying \eqref{eq:scale}, there exist $K,a,b,S$ as above with $|S|\le12$ such that every partition into independent sets with a $2$-degenerate quotient has a part of diameter at least $c\rho$.
        One may take $c=1/500$.
    \end{enumerate}
\end{theorem}

A $2$-degenerate graph is $3$-choosable.
Indeed, one can successively remove vertices of degree at most two and then color them from lists of three colors in reverse order.
In particular, assigning to each point the color of its part gives a proper $3$-coloring of $G_\beta(S)$.
The list-coloring conclusion applies to the quotient, since lists prescribed at individual points of a part need not have a common color.

For a common error $\alpha=\beta=\varepsilon$ we obtain parts of diameter $O(\sqrt\varepsilon)$ whenever $d\ge c_0\sqrt\varepsilon$, with a constant depending only on $c_0>0$.
The second example in Section~\ref{sec:sharp} shows that the order of this separation condition is necessary.
For $\beta=0$ and fixed $d$ the optimal order is instead $\alpha$.
This distinction is important in the proof.
For fixed $d$ the projection onto a sphere can introduce an error of order $\alpha$ in squared edge lengths, and taking a square root at this stage would lose the linear estimate.

Our proof also gives a description of the graph before forming the quotient when the points are sufficiently separated.
A \emph{convex thrackle} is a straight-line drawing of a graph on points in strictly convex position in the plane such that any two edges meet.
Every finite graph admitting such a drawing is $2$-degenerate, as we explain after Lemma~\ref{lem:order}.
For the structure of maximal convex thrackles, see \cite[pp.~2--3]{FaJoVaWo2026}.

\begin{corollary}\label{cor:separated}
    There is an absolute constant $C_1$ such that, under \eqref{eq:scale}, if $S\subset N_\alpha(a,b)$ and $|x-y|>C_1\rho$ for all distinct $x,y\in S$, then $G_\beta(S)$ admits a convex thrackle drawing.
    The same conclusion holds for every finite $S\subset N_0(a,b)$ with $\beta=0$.
\end{corollary}

Can we obtain a convex thrackle drawing of the quotient at the same scale?
The difficulty is that edges incident with one part may be witnessed by different points of that part.
In fact, even excluding a four-cycle requires a larger scale.
A four-cycle has two pairs of opposite edges, both of which would have to cross in a convex thrackle.
Only one of the three pairings of four points in convex position gives a crossing.
Here $C_4$-free means that the graph contains no four-cycle, even as a noninduced subgraph.

\begin{theorem}\label{thm:thrackle}
    After decreasing $\rho_0$ if necessary, the following assertions hold under \eqref{eq:scale}, with absolute constants $c',C'>0$.
    \begin{enumerate}
        \item[\textup{(i)}] Every $S\subset N_\alpha(a,b)$ has a finite partition into relatively Borel independent sets of diameter at most $C'\rho^{2/3}$ whose quotient graph admits a convex thrackle drawing.
        \item[\textup{(ii)}] For each choice of $0<d\le1$ and $\alpha,\beta$ satisfying \eqref{eq:scale}, there exist $K,a,b,S$ as above with $|S|=O(\rho^{-2/3})$ such that every partition into independent sets with a $C_4$-free quotient has a part of diameter at least $c'\rho^{2/3}$.
        One may take $c'=1/40$.
    \end{enumerate}
\end{theorem}

Thus for fixed $d$ and $\alpha=\beta=\varepsilon$ the two optimal orders are $\varepsilon^{1/2}$ and $\varepsilon^{1/3}$.
The distinction persists for exact edges, when the two orders are $\alpha$ and $\alpha^{2/3}$.

Section~\ref{sec:order} gives a partition lemma for graphs with a cyclic order.
In Section~\ref{sec:geometry} we construct such an order and estimate how far two edges can be from crossing.
This proves the first upper bound, and Section~\ref{sec:sharp} gives matching examples.
For the second bound we use a finer estimate to choose the cuts in the cyclic order simultaneously.
Section~\ref{sec:thrackle} gives this argument and a construction showing why the exponent changes.

\section{A partition lemma for a cyclic order}\label{sec:order}

Let $G$ be a finite graph whose vertices are assigned coordinates in $\T=\R/\mathbb Z$.
The coordinates need not be distinct, but the ends of each edge must have different coordinates.
Write $E$ for the set of all pairs $(x,y)$ of real lifts of the coordinates of the ends of an edge such that $x<y<x+1$.
Thus $(y,x+1)\in E$ whenever $(x,y)\in E$, and $E$ is invariant under simultaneous integer translations.

\begin{lemma}\label{lem:order}
    Suppose that $0<100r<\gamma\le 1/2$ and
    \begin{equation}\label{eq:gap}
        \gamma\le y-x\le1-\gamma \qquad ((x,y)\in E).
    \end{equation}
    Suppose further that, for $(x,y),(x',y')\in E$,
    \begin{equation}\label{eq:order}
        x'>x+r\quad\Longrightarrow\quad y'\ge y-r.
    \end{equation}
    Then $\T$ can be partitioned into half-open intervals of length at most $12r$ whose nonempty vertex sets are independent and have a $2$-degenerate quotient graph.
\end{lemma}

\begin{proof}
    We first find an interval $P$ all of whose neighbors lie in a single interval $Q$.
    Consider the nondecreasing function
    $$
        F(t)=\sup\bigl(\{t+\gamma\}\cup\{v:(u,v)\in E,\ u\le t\}\bigr).
    $$
    We have $t+\gamma\le F(t)\le t+1-\gamma$ and $F(t+1)=F(t)+1$.
    By \eqref{eq:gap} and \eqref{eq:order}, for $(x,y)\in E$,
    \begin{equation}\label{eq:envelope}
        x>t+r\quad\Longrightarrow\quad y\ge F(t)-r.
    \end{equation}
    Since $F(t)-t$ is periodic, the mean of $F(p+2r)-F(p-2r)$ over a period is $4r$.
    Choose $p$ for which this difference is at most $4r$ and put $q=F(p-2r)$.
    We use the following four consecutive intervals in $[p,p+1)$.
    $$
        \begin{aligned}
            P&=[p,p+2r), & A&=[p+2r,q-2r),\\
            Q&=[q-2r,q+6r), & B&=[q+6r,p+1).
        \end{aligned}
    $$
    Both $A$ and $B$ have length at least $\gamma-6r$.
    If $(x,y)\in E$ and $x\in P$, then \eqref{eq:envelope} and the definition of $F$ give
    $$
        q-r\le y\le F(p+2r)\le q+4r.
    $$
    Thus the only possible neighbor of $P$ is $Q$.

    Neither $A$ nor $B$ contains both ends of an edge.
    Indeed, for an edge within $A$, take the lift from the smaller coordinate to the larger one.
    Then \eqref{eq:envelope} gives $y\ge q-r$, whereas $y<q-2r$.
    For an edge within $B$, lift it from the larger coordinate to the smaller one plus one.
    Since $x-1<p$, we obtain $y-1\le F(p+2r)\le q+4r$, whereas $y-1\ge q+6r$.

    If $Q$ has neighbors in $A$, mark the last such coordinate $t_A$.
    If it has neighbors in $B$, mark the first such coordinate $t_B$.
    Subdivide each of $A$ and $B$ into equal half-open intervals of length between $3r$ and $6r$, using $\lfloor l/(3r)\rfloor$ intervals for a side of length $l$.
    On each side erase any interior division point at distance at most $r$ from the mark on that side.
    At most one division point is erased on either side.
    The resulting intervals have lengths between $3r$ and $12r$.
    Together with $P$ and $Q$ they give the required partition.
    Independence follows from \eqref{eq:gap}.

    To verify degeneracy, ignore empty parts and first remove $P$.
    If $t_A$ exists, every coordinate $x$ in a part strictly preceding the part containing $t_A$ satisfies $x<t_A-r$.
    Comparing $(x,y)\in E$ with the edge $(t_A,v)$ to $Q$ in \eqref{eq:order}, we have
    $$
        y\le v+r<q+7r.
    $$
    Hence such a part can see only $Q$ and the first interval of $B$.
    Similarly, for a part strictly following the part containing $t_B$ we have $x>t_B+r$.
    The edge $(t_B,v)$ to $Q$ now has $v\in Q+1$, so $y\ge v-r\ge q+1-3r$.
    The only possible neighbors are $Q$ and the last interval of $A$.
    Remove all the parts just described, omitting the operation on a side without a mark.
    At most one neighbor of $Q$ remains on either side, and we may remove $Q$.

    The remaining graph is bipartite, with the two sides ordered by $A$ and $B$.
    If some nonempty subgraph had minimum degree at least three, let $A_1,A_2,A_3$ and $B_1,B_2,B_3$ be its first three parts on each side.
    There would be edges $A_1B_j$ and $A_iB_1$ with $i,j\ge3$.
    Choose lifts $(x,y)$ and $(x',y')$ of witnessing edges from $A$ to $B$ in this order.
    The intervening intervals $A_2$ and $B_2$ give $x'>x+r$ and $y>y'+r$, contrary to \eqref{eq:order}.
\end{proof}

For a finite convex thrackle, assign distinct coordinates in $\T$ in the order of the vertices along the convex hull.
Then \eqref{eq:gap} holds for some $\gamma>0$.
Two lifts with $x<x'$ and $y'<y$ would give two disjoint segments, so \eqref{eq:order} holds for every $r>0$.
Taking $12r$ smaller than the minimum separation of the coordinates in Lemma~\ref{lem:order} gives $2$-degeneracy.

\section{The geometry of a common neighborhood}\label{sec:geometry}

We first treat a finite set $S$.
Implicit constants are absolute unless a dependence is indicated.
We may decrease $\rho_0$ a finite number of times.
Write $S'$ for the set of nonisolated vertices of $G_\beta(S)$ and suppose for the moment that $S'\ne\varnothing$.

\subsection{Reduction to a spherical convex set}

Take $a,b=\pm(d/2,0,0,0)$ and write $x=(t_x,u_x)\in\R\times\R^3$.
Put
$$
    R^2=1-d^2/4,\qquad h=1-\frac{1}{2R^2},\qquad D=\arccos h.
$$
Thus $\sqrt3/2\le R\le1$ and $1/3\le h\le1/2$.
Taking the difference and the mean of the squared distances to the anchors gives
$$
    |t_x|\le\alpha/d,\qquad
    R^2-2\alpha\le t_x^2+|u_x|^2\le R^2.
$$
In particular, $u_x\ne0$ for small $\rho_0$.
Let $v_x=u_x/|u_x|$ and put $\omega=\alpha+(\alpha/d)^2+\beta$.
Since $|u_x|=R+O(\omega)$, we have
$$
    \begin{aligned}
        |x-y|^2
        &=(t_x-t_y)^2+(|u_x|-|u_y|)^2+|u_x||u_y|\,|v_x-v_y|^2\\
        &=R^2|v_x-v_y|^2+O(\omega).
    \end{aligned}
$$
Denote angular distance on $\sph$ by $\distS$.
Since $h$ stays in a compact subinterval of $(-1,1)$, there is an absolute constant $L$ such that, for $\eta=L\omega$,
\begin{equation}\label{eq:angular}
    \begin{aligned}
        \distS(v_x,v_y)&\le D+\eta && (x,y\in S'),\\
        \distS(v_x,v_y)&\ge D-\eta && (xy\in E(G_\beta(S))).
    \end{aligned}
\end{equation}
We have $\omega=O(\rho)$.
In particular, $\Delta=D+\eta\le\Delta_0<\pi/2$ for some absolute $\Delta_0$.

The spherical convex hull of the points $v_x$ may be arbitrarily thin.
We enlarge it before introducing a coordinate on its boundary.

\begin{lemma}\label{lem:cap}
    There is a compact spherically convex set $H\subset\sph$ of angular diameter at most $\Delta$ containing all $v_x$, $x\in S'$, and a spherical ball of absolute radius $\kappa>0$.
    At each $P\in\partial H$ there is a closed spherical cap of radius $\Delta$ containing $H$ with $P$ on its boundary.
    Fix one neighbor $x^*$ of each $x\in S'$.
    One can choose $z_x\in\partial H$ such that
    \begin{equation}\label{eq:boundary}
        \distS(v_x,z_x)\le2\eta,\qquad |x-(0,Rz_x)|=O(\rho).
    \end{equation}
    Moreover,
    \begin{equation}\label{eq:span}
        u_x=\lambda_x z_x+\mu_x z_{x^*}+O(\rho^2),
        \qquad \lambda_x=R+O(\rho),\quad \mu_x=O(\rho).
    \end{equation}
    The boundary of $H$ admits a bi-Lipschitz parametrization by $\T$ with absolute constants.
\end{lemma}

\begin{proof}
    Let $\mathcal C$ be the set of centers of the closed spherical caps of radius $\Delta$ containing every $v_x$.
    By \eqref{eq:angular} it contains all the $v_x$.
    Let $H$ be the intersection of these caps, which are spherically convex since $\Delta<\pi/2$.
    Each $w\in H$ is within angular distance $\Delta$ of every $v_x$, so $w\in\mathcal C$.
    Thus $H$ has angular diameter at most $\Delta$.
    At each boundary point at least one defining inequality is an equality by compactness of $\mathcal C$.

    Take the images $u,v$ of the ends of any edge and put $m=(u+v)/|u+v|$.
    For each $w\in\mathcal C$, \eqref{eq:angular} gives
    $$
        \ip{m}{w}\ge
        \frac{\cos(D+\eta)}{\sqrt{(1+\cos(D-\eta))/2}}.
    $$
    At $\eta=0$ the right-hand side is strictly greater than $h=\cos D$, uniformly for $1/3\le h\le1/2$.
    Consequently we can fix $\kappa>0$ so small that $2\kappa<D$ and $\distS(m,w)\le D-2\kappa$ for all $w$, provided $\rho_0$ is small enough.
    Hence the closed spherical ball of radius $\kappa$ about $m$ lies in every defining cap.

    Given $x\in S'$, extend the shorter arc from $v_{x^*}$ through $v_x$ until it reaches the boundary of $H$.
    If $v_x$ is on the boundary, take $z_x=v_x$.
    Otherwise the extension has length at most $\Delta-(D-\eta)=2\eta$.
    The second estimate in \eqref{eq:boundary} follows from the bounds on $t_x$ and $|u_x|$.
    Now $u_x$ lies in the span of $z_x,v_{x^*}$, whose angle stays bounded away from $0$ and $\pi$.
    Since $u_x-Rz_x=O(\rho)$, the coefficients of $u_x$ in this basis are $R+O(\rho)$ and $O(\rho)$, respectively.
    Replacing $v_{x^*}$ by $z_{x^*}$ in the second term costs only $O(\rho^2)$, proving \eqref{eq:span}.

    The gnomonic projection
    $$
        w\longmapsto \frac{w}{\ip{m}{w}}-m
    $$
    takes $H$ onto a planar convex set $V\subset m^\perp$ between the concentric disks of radii $\tan\kappa$ and $\tan\Delta$.
    The projection and its inverse $z\mapsto(m+z)/|m+z|$ are uniformly Lipschitz on these sets.
    If $p_V$ is the Minkowski functional of $V$, subadditivity gives
    $$
        |p_V(x)-p_V(y)|\le |x-y|/\tan\kappa .
    $$
    On the unit circle $p_V$ is bounded below by $1/\tan\Delta$.
    Hence $e\mapsto e/p_V(e)$ is Lipschitz there, and its inverse is Lipschitz since $|z|\ge\tan\kappa$ on $\partial V$.
    Parametrizing the unit circle by $\T$ completes the proof.
\end{proof}

\subsection{The order of two edges}

Orient $\partial H$ so that for three boundary points $x,y,z$ in positive cyclic order one has
$$
    \trip{x}{y}{z}:=\det(x,y,z)\ge0.
$$
Indeed, rescaling to the plane $\ip{m}{w}=1$ preserves the sign of the determinant, and the assertion then follows from planar convexity.
For every edge $xy$, \eqref{eq:angular} and \eqref{eq:boundary} yield
\begin{equation}\label{eq:long}
    D-5\eta\le \distS(z_x,z_y)\le D+\eta .
\end{equation}

Two edges with nonalternating ends leave two gaps between them on the boundary.
The smaller gap is always $O(\rho)$.
For Theorem~\ref{thm:thrackle} we need a finer bound when the other gap is large and the chosen neighbors of the nearby ends lie close to that gap.

\begin{lemma}\label{lem:chord}
    Let $X_1Y_2$ and $X_2Y_1$ be edges such that
    $$
        P_1=z_{X_1},\quad P_2=z_{X_2},\quad Q_1=z_{Y_1},\quad Q_2=z_{Y_2}
    $$
    are distinct and occur in this positive cyclic order on $\partial H$.
    Put $s=|P_1-P_2|$ and $t=|Q_2-Q_1|$.
    Then $\min\{s,t\}=O(\rho)$.
    Moreover, if $s\le t$ and $w=\max_{i,j=1,2}|z_{X_i^*}-Q_j|$, then
    \begin{equation}\label{eq:finer}
        s=O\left(\rho w+\frac{\rho^2}{t}\right).
    \end{equation}
\end{lemma}

\begin{proof}
    We first show that $\min\{s,t\}\to0$ as $\rho\to0$.
    Along any sequence pass to a subsequence on which the four points and $D$ converge.
    The shorter arcs $P_1Q_1$ and $P_2Q_2$ intersect, since their gnomonic images are the diagonals of a convex quadrilateral.
    Pass to a further subsequence on which an intersection point converges to $o$.
    For this paragraph only, use the same letters for the limiting points and write $D_*$ for the limit of $D$.
    Going through $o$ and using \eqref{eq:long} gives
    $$
        \begin{aligned}
            2D_*&=\distS(P_1,Q_2)+\distS(P_2,Q_1)\\
            &\le\distS(P_1,Q_1)+\distS(P_2,Q_2)\le2D_*.
        \end{aligned}
    $$
    Equality puts $o$ on $P_1Q_2$ as well.
    If $o\ne P_1$, the arcs $P_1Q_1$ and $P_1Q_2$ have a common initial segment and equal length $D_*<\pi$, so $Q_1=Q_2$.
    If $o=P_1$, then $P_1$ lies on $P_2Q_2$ at distance $D_*$ from $Q_2$, so $P_1=P_2$.

    We now work with the original points.
    Interchanging the pairs of $P$'s and $Q$'s if necessary, suppose $s\le t$.
    Put
    $$
        p=\frac{P_1+P_2}{2},\quad q=\frac{Q_1+Q_2}{2},\quad
        U=\frac{P_1-P_2}{s},\quad V=\frac{Q_2-Q_1}{t},\quad n=p\times q.
    $$
    By the orientation of the boundary,
    $$
        \ip{U}{n}=\frac{\trip{P_1}{P_2}{Q_1}+\trip{P_1}{P_2}{Q_2}}{2s}\ge0,
        \qquad
        \ip{V}{n}=\frac{\trip{p}{Q_1}{Q_2}}{t}\ge0.
    $$

    In fact $\ip{U}{n}\ge b_0$ for some absolute $b_0>0$.
    Otherwise take a sequence with $\rho\to0$ and $\ip{U}{n}\to0$.
    Since $s\to0$, we may assume that $P_1,P_2\to P$, $Q_1\to Q$ and $U\to U_0$.
    By \eqref{eq:long}, $\ip{P}{Q}=h_*$ for some $h_*\in[1/3,1/2]$.
    Both summands in $2\ip{U}{n}=\trip{U}{p}{Q_1}+\trip{U}{p}{Q_2}$ are nonnegative, so $\trip{U_0}{P}{Q}=0$.
    Since $U_0$ is a unit vector perpendicular to $P$, it is parallel to $Q-h_*P$.
    Take cap centers $c_i$ at $P_i$ as in Lemma~\ref{lem:cap}.
    We have
    $$
        \ip{c_1}{U}\le0\le\ip{c_2}{U}
    $$
    because $\ip{c_i}{P_i}=\cos\Delta$ and both caps contain both points.
    Yet any limit $c$ of either center satisfies
    $$
        \ip{c}{Q-h_*P}\ge h_*-h_*^2>0,
    $$
    since both caps contain $Q_1$.
    This contradicts the opposite weak signs and proves the claim.

    Write $N=n/|n|$.
    The diameter bound and \eqref{eq:long} give
    $$
        \ip{P_1}{Q_2-Q_1}\le C_3\rho,\qquad
        \ip{P_2}{Q_2-Q_1}\ge-C_3\rho
    $$
    for an absolute $C_3$.
    Replacing each $P_i$ by $p$ costs at most $st/2$.
    Thus $|\ip{p}{V}|=O(\rho/t+s)$.
    Since $V\perp q$ and $|p\times q|\ge b_0$, the projection of $V$ onto the span of $p,q$ is $O(\rho/t+s)$.
    As $\ip{V}{N}\ge0$, this gives
    \begin{equation}\label{eq:normal}
        |V-N|=O(\rho/t+s).
    \end{equation}

    We return to the original distances in $\R^4$.
    The two edges give
    \begin{equation}\label{eq:four}
        \begin{aligned}
            2\ip{X_1-X_2}{Y_2-Y_1}
            &=|X_1-Y_1|^2+|X_2-Y_2|^2\\
            &\quad -|X_1-Y_2|^2-|X_2-Y_1|^2\\
            &\le 4\beta\le4\rho^2.
        \end{aligned}
    \end{equation}
    By \eqref{eq:boundary},
    $$
        X_1-X_2=Rs(0,U)+O(\rho),\qquad Y_2-Y_1=Rt(0,V)+O(\rho).
    $$
    If $s/\rho\to\infty$ along a sequence, then $V-N\to0$ by \eqref{eq:normal} and $\ip{U}{V}\ge b_0/2$ eventually.
    Dividing \eqref{eq:four} by $st$ gives a contradiction.
    This proves the first assertion.

    We keep $s\le t$, so $s=O(\rho)$.
    Now \eqref{eq:normal} gives $Y_2-Y_1=Rt(0,N)+O(\rho)$, while $|X_1-X_2|=O(\rho)$.
    Since $N\perp p,q$, we have
    $$
        |\ip{N}{P_i}|\le s/2,\qquad
        |\ip{N}{z_{X_i^*}}|\le |z_{X_i^*}-q|\le w.
    $$
    Using \eqref{eq:span} instead of the coarser estimate \eqref{eq:boundary} gives
    $$
        \ip{N}{u_{X_1}-u_{X_2}}
        =Rs\ip{N}{U}+O(\rho s+\rho w+\rho^2).
    $$
    Substitution in \eqref{eq:four} and $\ip{N}{U}\ge b_0$ give
    $st=O(\rho wt+\rho^2)$, proving \eqref{eq:finer}.
\end{proof}

\subsection{Proof of the upper bound}

\begin{proof}[Proof of Theorem~\ref{thm:main}\,\textup{(i)}]
    First assume that $S$ is finite.
    If it has no edges, use singletons.
    Otherwise assign to each $x\in S'$ the coordinate of $z_x$ in the parametrization of Lemma~\ref{lem:cap}, with the orientation fixed above.
    By \eqref{eq:long}, the lifts of the edges satisfy \eqref{eq:gap} with an absolute $\gamma>0$.

    For two such lifts $(x,y)$ and $(x',y')$ with $x<x'$ and $y'<y$ we have
    $$
        x<x'<y'<y<x+1.
    $$
    Applying Lemma~\ref{lem:chord} to the vertices with successive coordinates $x,x',y',y$ and using the Lipschitz inverse of the parametrization, we see that one of the gaps $x'-x$ and $y-y'$ is $O(\rho)$ in the circle metric.
    Both gaps are smaller than $1-\gamma$ by \eqref{eq:gap}.
    Hence the smaller gap on the line is also $O(\rho)$.
    This proves \eqref{eq:order} with $r=C_2\rho$ for some absolute $C_2$.

    Decrease $\rho_0$ so that $100r<\gamma$ and apply Lemma~\ref{lem:order}.
    The images $z_x$ in each part have diameter $O(r)$, so \eqref{eq:boundary} gives diameter $O(\rho)$ for the corresponding points in $S'$.
    We add the isolated points as singletons.

    For an arbitrary nonempty $S$, take a finite $\tau$-net $S_0\subset S$ with $\tau=\rho^2$, which exists by boundedness in $\R^4$.
    Map each point to a nearest point of $S_0$, breaking ties by a fixed enumeration.
    This map has relatively Borel fibers.
    The two images of an edge have distance at least $1-\beta-2\tau>0$.
    Apply the finite case to $S_0$ with the same $\alpha$ and with $\beta'=\beta+2\tau$.
    This is possible after decreasing the final constant $\rho_0$, since
    $$
        \sqrt{\beta'}+\alpha/d\le(1+\sqrt2)\rho .
    $$
    The inverse images of the parts are independent, their diameters increase by at most $2\tau$, and their quotient graph is a subgraph of the quotient for $G_{\beta'}(S_0)$.
    This proves the assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:separated}]
    Under the separation assumption $S$ is finite.
    We may assume that it has at least one edge.
    By Lemma~\ref{lem:cap} and \eqref{eq:boundary}, points of $S'$ with circular coordinate distance at most $C_2\rho$ are at Euclidean distance $O(\rho)$.
    Choose $C_1$ large enough to exclude such pairs.
    Draw the vertices of $S'$ on a circle in their cyclic order and join adjacent vertices by chords.
    Two disjoint edges with nonalternating ends would give lifts $x<x'<y'<y<x+1$ with $x'-x>C_2\rho$ and $y-y'>C_2\rho$, contrary to \eqref{eq:order}.
    Isolated vertices can be inserted anywhere on the circle.
    For a finite set of exact common neighbors, apply the first assertion with $\beta=0$ and $\alpha>0$ sufficiently small.
    Taking $C\alpha/d$ smaller than the minimum separation also forces the partition in Theorem~\ref{thm:main}\,\textup{(i)} to consist of singletons, giving $2$-degeneracy in the exact case.
\end{proof}

One consequence of Theorem~\ref{thm:main} is that a set requiring four colors determines the position of a common anchor up to a linear error.

\begin{corollary}\label{cor:localization}
    Let $F\subset K$ and suppose that $G_\beta(F)$ is not $3$-colorable, where $\sqrt\beta\le\rho_0/2$.
    If the set
    $$
        D_\alpha(F)=\{a\in K: |a-x|\ge1-\alpha\text{ for all }x\in F\}
    $$
    is nonempty, then $\diam D_\alpha(F)\le 2\alpha/\rho_0$.
\end{corollary}

\begin{proof}
    For $\alpha>0$, any two points in $D_\alpha(F)$ at distance greater than $2\alpha/\rho_0$ would serve as anchors in Theorem~\ref{thm:main}\,\textup{(i)}, giving a $3$-coloring of $F$.
    For $\alpha=0$, let the positive error decrease to zero.
\end{proof}

\section{Sharpness}\label{sec:sharp}

In a finite graph of minimum degree at least three, a $2$-degenerate quotient must identify two vertices.
We therefore seek examples of such graphs with well-separated vertices.

\subsection{The edge error}

Take $a,b=\pm(d/2)e_4$ and let
$$
    x(\theta)=\left(\tfrac12\cos\theta,\tfrac12\sin\theta,
        \sqrt{\tfrac34-d^2/4},0\right).
$$
All these points are at distance one from both anchors.
For $\beta>0$ put $s=\sqrt\beta$ and take the three angles $-s,0,s$ and their translates by $\pi$.
The resulting six points have diameter one.
The distance between any two points from opposite triples is at least $\cos s\ge1-\beta$.
Thus $G_\beta(S)$ contains a spanning $K_{3,3}$, and the minimum separation is $\sin(s/2)\ge s/\pi$ for small $s$.

\subsection{The anchor error}

For the second example we prescribe eighteen contacts between two groups of six points.
Equilateral triangles in the last two coordinates reduce the construction to two scalar equations.

\begin{lemma}\label{lem:twelve}
    For $1/4\le h\le1/2$ and $0<t\le1/50$ there are twelve unit vectors in $\R^4$ with the following properties.
    \begin{enumerate}
        \item[\textup{(i)}] All pairwise scalar products are at least $h$, and each vector has scalar product $h$ with exactly three others.
        \item[\textup{(ii)}] Distinct vectors are at distance at least $t/4$, and each last coordinate has absolute value at most $4t$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Let $u_1,u_2,u_3$ be unit vectors in $\R^2$ with $\ip{u_i}{u_j}=-1/2$ for $i\ne j$.
    Write $\R^4=\R^2\oplus\R^2$ and set
    $$
        A=\sqrt{1-t^2-t^4},\qquad B=\sqrt{1-t^2/16}.
    $$
    Our first group consists of the vectors
    $$
        X_j=(A,t^2,t u_j),\qquad X'_j=(B,0,-t u_j/4)
        \qquad (1\le j\le3).
    $$

    For the second group we seek vectors
    $$
        Y_i^\sigma=(\xi,\zeta,\sigma k t u_i),\qquad
        \sigma\in\{+1,-1\},\quad 1/2\le k\le4,
    $$
    with $\xi,\zeta,k$ depending on $\sigma$ but independent of $i$.
    For fixed $i$ and $\sigma$ we have
    \begin{equation}\label{eq:minima}
        \begin{aligned}
            \min_j\ip{X_j}{Y_i^\sigma}&=A\xi+t^2\zeta-a_\sigma k t^2,\\
            \min_j\ip{X'_j}{Y_i^\sigma}&=B\xi-b_\sigma k t^2,
        \end{aligned}
    \end{equation}
    where
    $$
        (a_+,b_+)=(1/2,1/4),\qquad (a_-,b_-)=(1,1/8).
    $$
    For the plus sign the minima are attained at $j\ne i$ in the first line and at $j=i$ in the second.
    For the minus sign these roles are reversed.

    To make both minima equal to $h$, put
    $$
        \xi(k)=\frac{h+b_\sigma k t^2}{B},\qquad
        \zeta(k)=\sqrt{1-\xi(k)^2-k^2t^2}.
    $$
    The second minimum is now $h$, and the first equals $h$ precisely when
    \begin{equation}\label{eq:scalar}
        \zeta(k)-\frac{B-A}{t^2}\xi(k)=(a_\sigma-b_\sigma)k.
    \end{equation}
    Throughout $[1/2,4]$,
    $$
        0<\xi(k)<0.51,\qquad \zeta(k)>0.85,\qquad
        0<\frac{B-A}{t^2}=\frac{15/16+t^2}{B+A}<\frac12.
    $$
    Hence the left-hand side of \eqref{eq:scalar} lies strictly between $1/2$ and $1$.
    The right-hand side is at most $7/16$ at $k=1/2$ and at least one at $k=4$.
    Continuity gives a solution for each sign.

    The vectors have norm one.
    By \eqref{eq:minima} every $Y_i^\sigma$ has precisely three contacts, and the same count holds for each $X_j$ and $X'_j$ by the description of the minimizing indices.
    Within the first group the scalar products are at least $A^2-t^2>1/2$.
    Within the second group they are at least $0.85^2-16t^2>1/2$.
    Scalar products between the groups are at most $0.51+5t^2<0.52$, so points in different groups are separated by more than $t/4$.
    Within either group the last two coordinates lie on six distinct rays making angles of at least $\pi/3$, at distances at least $t/4$ from the origin.
    This gives the asserted separation within each group as well.
    The bound on the last coordinate is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\,\textup{(ii)}]
    For $\alpha>0$, which we may assume to be at most $1/6$, set
    $$
        R_0^2=1-\frac{d^2}{4}-\frac{\alpha}{2},\qquad
        h=1-\frac{1}{2R_0^2},\qquad t=\frac1{50}\min\{1,\alpha/d\}.
    $$
    Then $2/3\le R_0^2\le1$ and $1/4\le h\le1/2$.
    Take $a,b=\pm(d/2)e_4$ and let $S$ consist of the vectors in Lemma~\ref{lem:twelve} multiplied by $R_0$.
    Since $2R_0^2(1-h)=1$, the set $S$ has diameter one and $G_0(S)$ is $3$-regular.
    For $x\in S$ we have $d|x_4|\le4dt\le 2\alpha/25$, so the squared distances $1-\alpha/2\pm d x_4$ to the anchors lie in $[1-\alpha,1]$.
    Thus $K=S\cup\{a,b\}$ has diameter one and $S\subset N_\alpha(a,b)$.
    The minimum separation in $S$ is at least $R_0t/4\ge t/5$.
    Consequently the largest part has diameter at least $\min\{1,\alpha/d\}/250$ even for $\beta=0$.

    Under \eqref{eq:scale}, choosing the larger of the two bounds and omitting any zero term gives
    $$
        \max\left\{\frac{\sqrt\beta}{\pi},\frac{\alpha}{250d}\right\}
        \ge\frac{\rho}{500} .
    $$
    Thus $c=1/500$ suffices.
\end{proof}

\begin{remark}
    Let $\alpha=\beta=\varepsilon\to0$ and $d=o(\sqrt\varepsilon)$.
    The twelve-point example forces a part whose diameter divided by $\sqrt\varepsilon$ tends to infinity, even when $\varepsilon/d\to0$.
    This remains true if we require that no four points of $K$ be pairwise at distance at least a prescribed $\lambda\in(0,1)$.
    To see this, replace $1/50$ in the definition of $t$ by a sufficiently small positive constant depending on $\lambda$.
    Both groups have diameter $O(t)$ uniformly in $h$, since $\xi(k)=h+O(t^2)$, $\zeta(k)=\sqrt{1-h^2}+O(t^2)$ and $k\le4$.
    Each group and, for small $\varepsilon$, the pair of anchors then have diameter less than $\lambda$.
\end{remark}

\begin{remark}
    If $0<d\le\alpha$, the required partition may fail to exist.
    Take a regular $4$-simplex of side one with vertex $a$ and let $S$ be its other four vertices.
    Choose $b$ on an edge from $a$ at distance $d$ from $a$.
    The distances from $b$ to $S$ lie in $[1-d,1]$.
    Yet $G_0(S)$ is complete, so its only partition into independent sets has quotient $K_4$.
\end{remark}

\section{Quotients admitting a convex thrackle drawing}\label{sec:thrackle}

\subsection{Choosing the cuts}

We use the cyclic order from Section~\ref{sec:geometry}.
The obstruction to a convex thrackle drawing is a pair of edges with nonalternating ends lying in four distinct parts.
To prevent this we must avoid cutting both gaps between the edges.
We first estimate the set of forbidden pairs of cuts and then choose the cuts simultaneously.

\begin{proof}[Proof of Theorem~\ref{thm:thrackle}\,\textup{(i)}]
    Suppose first that $S$ is finite and has at least one edge.
    Use the coordinates of $S'$ from the proof of Theorem~\ref{thm:main}, with $r=C_2\rho$ and $\delta=\rho^{1/3}$.
    Recall the function $F$ from the proof of Lemma~\ref{lem:order} and the estimate \eqref{eq:envelope}.
    Call a real number $p$ a good cut if
    $$
        F(p+3r)-F(p-3r)\le\delta.
    $$
    This condition is periodic.
    Since the difference on the left has mean $6r$, the set of cuts that are not good has measure at most $6r/\delta=6C_2\delta^2$ per period.

    Call two lifts $(x,y),(x',y')\in E$ an inversion if $x<x'$ and $y'<y$.
    We claim that for some absolute $B>0$, whenever $p$ is good,
    \begin{equation}\label{eq:cuts}
        x<p<x',\qquad y-y'\ge\delta^2
        \quad\Longrightarrow\quad x'-x\le B\delta^4
    \end{equation}
    for every inversion.
    Indeed, $\delta^2>r$ for small $\rho$, so \eqref{eq:order} gives $x'-x\le r$.
    For any edge lift $(u,v)$ with $u=x$ or $u=x'$, \eqref{eq:envelope} yields
    $$
        F(p-3r)-r\le v\le F(p+3r).
    $$
    This interval contains $y,y'$ and the lifts of the two chosen neighbors of the vertices at $x,x'$.
    Its length is at most $\delta+r$.
    Moreover, $\delta^2\le y-y'<1-\gamma$, so the circular distance between $y$ and $y'$ is at least $\delta^2$.
    In the notation of Lemma~\ref{lem:chord}, the bi-Lipschitz bounds give $w=O(\delta)$, $t\ge c_0\delta^2$ for an absolute $c_0>0$ and $s=O(r)$.
    In particular, $s<t$ for small $\rho$.
    Thus \eqref{eq:finer} gives
    $$
        x'-x=O(s)=O\left(\rho\delta+\frac{\rho^2}{\delta^2}\right)=O(\delta^4).
    $$
    This proves \eqref{eq:cuts}.
    The choice $\delta=\rho^{1/3}$ balances the two terms and makes the measure of the discarded cuts of order at most $\delta^2$.

    Let $\mathcal B\subset\T^2$ be the union, over all inversions, of the images modulo one of the open rectangles
    $$
        (x,x')\times(y',y).
    $$
    This set is symmetric, since $(y',x'+1),(y,x+1)$ form the reverse inversion.
    For good $p$ write $\mathcal B_p=\{q\in\T:(p\bmod 1,q)\in\mathcal B\}$ and put $h_0=2B\delta^4$.
    We have
    \begin{equation}\label{eq:fiber}
        \mathcal B_p\subset [F(p-h_0)-\delta^2,F(p)]\pmod 1.
    \end{equation}
    Indeed, translate the inversion so that $x<p<x'$.
    Then $y\le F(p)$.
    If some $(u,v)\in E$ with $u\le p-h_0$ satisfied $v>y'+\delta^2$, the inversion $(u,v),(x',y')$ would contradict \eqref{eq:cuts}, since $x'-u>h_0$.
    Also $p-h_0+\gamma\le y'$ by \eqref{eq:gap}.
    Thus $F(p-h_0)\le y'+\delta^2$, proving \eqref{eq:fiber}.

    Divide $\T$ into equal intervals $I_1,\ldots,I_k$ of length $\ell$ with
    $$
        M\delta^2\le\ell\le2M\delta^2,
        \qquad k=\lfloor 1/(M\delta^2)\rfloor,
    $$
    where $M$ is a sufficiently large absolute constant and $\rho$ is sufficiently small.
    Each $I_i$ contains a set $J_i$ of good cuts of measure at least $\ell/2$.
    Choose $p_i$ independently and uniformly in $J_i$.
    For $i\ne j$ put $b_{ij}=\Pr((p_i,p_j)\in\mathcal B)$.
    Since the $J_j$ are disjoint, \eqref{eq:fiber} gives, with $|\mathcal B_p|$ denoting length,
    $$
        \begin{aligned}
            \sum_{j\ne i} b_{ij}
            &\le\frac{4}{\ell^2}\int_{J_i}|\mathcal B_p|\,dp\\
            &\le\frac{4}{\ell^2}\bigl(\ell\delta^2+h_0\bigr)
            \le\frac4M+\frac{8B}{M^2}\le\frac14 .
        \end{aligned}
    $$
    Here $F(p)-F(p-h_0)$ is nonnegative and its integral over a period is $h_0$.

    For completeness, let $P(L)$ be the probability of avoiding all forbidden pairs among the indices in $L\subset\{1,\ldots,k\}$.
    We show by induction on $|L|$ that $P(L)\ge P(L\setminus\{i\})/2$ for every $i\in L$.
    This holds for a singleton.
    A forbidden pair $i,j$ is independent of the choices outside $\{i,j\}$, so
    $$
        \begin{aligned}
            P(L)&\ge P(L\setminus\{i\})-
            \sum_{j\in L\setminus\{i\}} b_{ij}P(L\setminus\{i,j\})\\
            &\ge P(L\setminus\{i\})\left(1-2\sum_{j\in L\setminus\{i\}}b_{ij}\right).
        \end{aligned}
    $$
    This proves the induction and gives positive probability of avoiding all forbidden pairs.
    We may also avoid the finitely many vertex coordinates.

    The cuts divide the circle into half-open intervals of length at most $2\ell<\gamma$.
    By \eqref{eq:gap} the parts are independent, and by \eqref{eq:boundary} and Lemma~\ref{lem:cap} their diameters in $\R^4$ are $O(\delta^2)$.
    Place the nonempty parts on a circle in their cyclic order.
    If two edges with four distinct ends did not cross, their witnessing edges could be lifted in the order $x<x'<y'<y<x+1$.
    There would be a cut in each of $(x,x')$ and $(y',y)$, a forbidden pair.
    This proves the drawing assertion.
    Isolated vertices may be added as singletons anywhere on the circle, which also handles an edgeless graph.

    For arbitrary $S$ apply the same finite net argument as in the proof of Theorem~\ref{thm:main}\,\textup{(i)}.
    The new scale is at most $(1+\sqrt2)^{2/3}\rho^{2/3}$, the increase in diameter is at most $2\rho^2$, and a subgraph inherits the drawing.
\end{proof}

\subsection{A chain of four-cycles}

The example has points $X_0,\ldots,X_n$ on a short arc in projection.
For each consecutive pair we supply two common neighbors which are far enough apart to belong to different parts.
Excluding a four-cycle then forces all the $X_j$ into a single part.
An alternating last coordinate makes the construction work even when $\beta=0$.

\begin{proof}[Proof of Theorem~\ref{thm:thrackle}\,\textup{(ii)}]
    Put
    $$
        m=\max\{\sqrt\beta,\alpha/d\},\qquad
        \tau=\frac{m^{2/3}}4,\qquad
        n=\left\lfloor\frac1{2\tau}\right\rfloor.
    $$
    Set $u=m/8$ if $m=\alpha/d$ and $u=0$ otherwise.
    Thus $\tau^3=m^2/64$.
    Take $a,b=\pm(d/2)e_4$ and write $e(\theta)=(\cos\theta,\sin\theta)$.
    All the points of $S$ will have squared norm $R_*^2$.
    Set
    $$
        R_*^2=1-d^2/4-du,\qquad \nu=R_*^2-1/2,\qquad
        p=\sqrt{R_*^2-\tau^2-u^2}.
    $$
    Two points of norm $R_*$ are at distance one precisely when their scalar product is $\nu$.
    Our first group consists of
    $$
        X_j=(\tau e(j\tau),p,(-1)^j u),\qquad 0\le j\le n.
    $$

    For the second group put $c_+=\cos(\tau/4)$ and $c_-=\cos(3\tau/4)$.
    When $u>0$ define
    $$
        g=\frac{c_++c_-}{2},\qquad w=\frac{\tau(c_+-c_-)}{2u}.
    $$
    Then $0<w\le u$, since $c_+-c_-\le\tau^2$ and $\tau^3=u^2$.
    When $u=0$ take $g=1$ and $w=0$.
    Choose $s\in(1/2,1)$ so that
    \begin{equation}\label{eq:chainradius}
        s^2(1+w^2)+q^2=R_*^2,\qquad q=\frac{\nu+\tau s g}{p}.
    \end{equation}
    Indeed, at $s=1/2$ we have $q=(R^2-1/2)/R+o(1)\le1/2+o(1)$ uniformly in $d$, where $R^2=1-d^2/4$.
    Thus the left-hand side is at most $1/2+o(1)$ while $R_*^2\ge3/4-o(1)$.
    At $s=1$ the left-hand side is greater than one, so continuity gives the desired $s$.

    For $0\le i<n$ and $\sigma\in\{+1,-1\}$ put
    $$
        \phi_i^\sigma=(i+1/2-\sigma/4)\tau,\qquad
        Y_i^\sigma=(-s e(\phi_i^\sigma),q,\sigma(-1)^i s w).
    $$
    Let $S$ consist of the $X_j$ and $Y_i^\sigma$, and put $K=S\cup\{a,b\}$.
    By \eqref{eq:chainradius} every point of $S$ has norm $R_*$ and last coordinate of absolute value at most $u$.
    Its squared distances to the anchors belong to $[1-2du,1]\subset[(1-\alpha)^2,1]$.
    The two groups have diameters at most $2\tau+2u$ and $1/2+2u$, respectively, since all angles lie in $[0,1/2]$.

    For pairs from different groups we have
    $$
        \ip{X_j}{Y_i^\sigma}-\nu
        =\tau s\bigl(g-\cos(j\tau-\phi_i^\sigma)\bigr)+\sigma(-1)^{i+j}u s w.
    $$
    If $u>0$, substitution gives zero at both $j=i$ and $j=i+1$ for each sign.
    Indeed, the two cosines are $c_+,c_-$ in one order or the other, and the last term cancels the deviation from their mean.
    Among indices of each parity the closest angle to $\phi_i^\sigma$ occurs at the corresponding one of $i,i+1$.
    The last term is constant on that parity, so the expression is nonnegative for all $j$.
    If $u=0$, the expression is nonnegative for all $j$.
    For $j=i,i+1$ it is at most $\tau^3=\beta/64$ by $1-\cos t\le t^2/2$.
    In this case the four squared distances are at least $1-2\tau^3\ge(1-\beta)^2$.
    Thus $\diam K\le1$, and in both cases $X_i,X_{i+1}$ are adjacent to both $Y_i^+$ and $Y_i^-$.

    For sufficiently small $\tau$,
    $$
        |Y_i^+-Y_i^-|\ge2s\sin(\tau/4)>\tau/5,\qquad
        |X_0-X_n|\ge2\tau\sin(n\tau/2)>\tau/5.
    $$
    Suppose that all parts are independent and have diameter less than $\tau/5$.
    The two $Y_i^\sigma$ belong to distinct parts, neither of which contains $X_i$ or $X_{i+1}$.
    If the quotient has no four-cycle, $X_i$ and $X_{i+1}$ must therefore lie in the same part for every $i$.
    This contradicts the separation of $X_0$ and $X_n$.
    Finally, $\tau/5=m^{2/3}/20\ge\rho^{2/3}/40$ and $|S|=3n+1=O(\rho^{-2/3})$.
\end{proof}

\end{document}